\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,mathtools,booktabs,xcolor}
\definecolor{ink}{HTML}{174965}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\usepackage{fancyhdr}
\allowdisplaybreaks
\title{\color{ink}\bfseries How many ordinary edge lengths can an affine change recover?}
\author{Akram Younso\\{\small Project director and contact}\\{\small\href{mailto:AkramYounso@protonmail.com}{AkramYounso@protonmail.com}}}
\date{16 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We study tree labelings modulo the number of vertices in which each nonzero difference up to sign occurs twice, with a single half-turn at even order. At prime order some affine image realizes more than two thirds of the ordinary lengths. This fraction is asymptotically sharp even on paths. For all sufficiently large primes congruent to seven modulo sixteen, we construct a cyclic terrace for which every affine image loses about one third of the lengths. We also give an exact averaging formula at composite orders and a binary tree example with linear loss at every order from eleven onward.
\end{abstract}

On a path, our starting labelings are precisely terraces for the
cyclic group, and a graceful order is a graceful permutation in
the terminology of Ollis et al.~\cite{opps}. Power sequences provide a
classical source of terraces~\cite{ap}. We ask how many distinct
ordinary lengths can be obtained from a \emph{fixed} labeling when
we may change both the generator and the cut in the circle.

Take a tree on $n\ge 3$ vertices with a bijection onto $\mathbb Z/n$.
Write $[x]$ for the least absolute value of a representative. Assume
there are two edges of each folded distance $1,\ldots,h$,
$h=\lfloor(n-1)/2\rfloor$, and one edge of distance $n/2$ if $n$ is
even. We call such a labeling a \emph{cyclic order}. Identify vertices with
their ranks. For a unit $a$ and any $t$, represent $ax+t$ in
$0,\ldots,n-1$ and define its defect by
\begin{equation*}
 D(a,t)=n-1-\#\{\text{distinct ordinary edge lengths}\}.
\end{equation*}
Each pair of edges of folded distance $r$ supplies either both ordinary
lengths $[ar],n-[ar]$ or just one of these. In the latter case call
the pair bad. Thus $D$ counts the bad pairs. The half-turn never costs
anything. A graceful order, meaning that every ordinary length from $1$ to $n-1$ occurs once, gives a cyclic order by reduction.

\textbf{Sharp asymptotic guarantee at prime order.} For an odd prime $p=n$
and $s$ pairs sharing an endpoint within the pair,
\begin{equation*}
  \mathbb E_{a,t} D(a,t)
    =h-\frac{(p+1)(2h+s)}{6p}
    \le \frac{(p-1)(2p-1)}{6p}.                              \tag{1}
\end{equation*}
In particular some affine change retains more than two thirds of the
ordinary lengths. For every sufficiently large prime $p=7\bmod16$
there is a cyclic order of a \textbf{path} with
\begin{equation*}
  D(a,t)=\frac{p-1}{3}+O(\sqrt p\,\log^2 p)
  \qquad\text{simultaneously for all }a,t.                   \tag{2}
\end{equation*}
There are infinitely many such primes. Thus even on paths the lost
fraction $1/3$ cannot be reduced by a positive constant in a uniform
guarantee over all sufficiently large prime orders. Any graceful
labeling must change at least
$(p-1)/6-O(\sqrt p\,\log^2 p)$ vertices of each order in (2), since a changed vertex
can supply at most two missing lengths.

For all orders $n\ge 11$ a simpler example below has
$D(a,t)\ge\lfloor(n-1)/10\rfloor$ everywhere. The conclusion
concerns a \textbf{given} cyclic order and its affine orbit. Paths of
course have graceful orders, for example by alternating the least
and greatest unused ranks. Obtaining some cyclic order and then
only changing the cut and unit would need a further condition on
the order obtained.

For example, the path in order $0,1,3,2,4$ modulo five has ordinary
lengths $1,2,1,2$. Translation by two gives $2,3,0,4,1$ with lengths
$1,3,4,3$. Thus the defect drops from two to one. The folded list
is unchanged.

\section{Average of one pair}

Write the two edges in parallel as $(x,x+r)$ and $(y,y+r)$, with
$\delta=y-x\ne0$. Given $a$, the translations at which the first
edge wraps in the forward direction form a cyclic interval of size
$u=ar\bmod n$. The second has the same size, displaced by $a\delta$
up to sign. Exactly one wrap is needed. The symmetric difference has
size $2\min([ar],[a\delta])$, by taking complements if $u>n/2$
and comparing two intervals of length at most half the circle.

Define $B(z)=\{z\}(1-\{z\})$. For real $x,y$ with distances
$\|x\|,\|y\|$ to the nearest integer,
\begin{equation*}
  2\min(\|x\|,\|y\|)=2B(x)+2B(y)-B(x+y)-B(x-y).
\end{equation*}
Both sides are invariant under sign changes and exchange. Expand
in $0\le x\le y\le1/2$. Apply this with $x=ar/p,y=a\delta/p$.
For any nonzero residue $w$ the average of $B(aw/p)$ over $a\ne0$
is $(p+1)/(6p)$ by summing the quadratic. Exactly one of $r\pm\delta$
vanishes if the edges meet, and neither vanishes otherwise. Thus the
probability of a good pair is $(p+1)/(2p)$ if incident, $(p+1)/(3p)$
otherwise. This gives (1).

\subsection*{An exact formula for composite orders}

Let $d(w)=n/\gcd(w,n)$ and put
\[
 J(w)=\frac16\left(1-\frac{\prod_{q\mid d(w),\,q\ {\rm prime}}(-q)}
                                   {d(w)^2}\right).
\]
In particular $J(0)=0$. For a uniform unit and an independent uniform
translation the probability that a pair is good equals
\[
 2J(r)+2J(\delta)-J(r+\delta)-J(r-\delta).
\]
Indeed, writing $d=d(w)$, reduction of units onto the units modulo $d$
is surjective by the Chinese remainder theorem, with equal fibers.
Thus $aw/n$ modulo one runs uniformly over reduced fractions of
denominator $d$. For $d>1$, summing the quadratic over all residues
modulo $k$ gives $(k-1/k)/6$. Inclusion and exclusion therefore gives
\[
 \sum_{\substack{0\le j<d\\(j,d)=1}} B(j/d)
 =\frac16\sum_{e\mid d}\mu(e)(d/e-e/d)
 =\frac16\left(\varphi(d)-\frac{\prod_{q\mid d,\ q\ {\rm prime}}(1-q)}d\right).
\]
Divide by $\varphi(d)$ to get $J(w)$, then apply the interval identity.
This proof also covers pairs meeting at a vertex.

For nonzero $w$, $5/36\le J(w)\le1/4$. Indeed a positive product
in the numerator requires at least two distinct primes, hence $d\ge6$,
and its absolute value is at most $d$. The upper bound follows directly
from $B$. Each pair is therefore good with probability at least
$4(5/36)-2(1/4)=1/18$. Some affine image has at least $h+\lceil h/18\rceil$
lengths, plus the half-turn when present. This rough bound applies even
to highly composite orders. For orders with least prime divisor $P$
tending to infinity, $J(w)=1/6+O(1/P)$ for nonzero $w$, so the retained
fraction is at least $2/3-O(1/P)$.

\section{A sharp bound for the binary tree example}

For $n\ge11$, on ranks $0,\ldots,n-1$ join each $j\ge1$ to $\lfloor j/2\rfloor$.
The two edges at distance $i\le h$ are $(i-1,2i-1),(i,2i)$,
and there is the required half-turn for even $n$. After complementing
the final ranks if necessary take $1\le a\le n/2$. Put
\begin{equation*}
  w_j=\left\lfloor\frac{aj+t}{n}\right\rfloor
          -\left\lfloor\frac{a(j-1)+t}{n}\right\rfloor .
\end{equation*}
The wrap counts in step units on the two spans differ by
$w_{2i}-w_i$. More precisely the two signed rank differences are
$ai$ minus $n$ times the two respective floor increments across the
spans. They agree exactly when $w_i=w_{2i}$. The residue is the same and differs from its negative, so equality
is precisely the bad-pair condition.

The binary word $w$ has no consecutive ones. The counts in any two
windows of the same size differ by at most one by telescoping.
In any block of five consecutive $i$ there must be an agreement
between $w_i$ and $w_{2i}$. Suppose instead that the two blocks
are complementary.

\par\noindent$\bullet$ If the full word contains 000 it cannot contain 101. Thus neither
  block has adjacent ones, and they must alternate. The first would
  contain 101.
\par\noindent$\bullet$ Otherwise the sampled block cannot contain 101. Indeed its ones
  force intervening zeros in the full word, producing 10001.
  The first block therefore has no 010. With no adjacent ones this
  leaves the three interior bits all zero, again impossible.

Disjoint blocks of five give the asserted bound. When $n=5k+2$ take
$a=(2n+1)/5$ and $t=n-a$. Here $\gcd(a,n)=1$ and
$\lfloor ja/n\rfloor=\lfloor 2j/5\rfloor$ for $-1\le j<n$.
The word read from $w_1$ repeats 10010 through the required range.
The two bits agree just at multiples of five.

\section{A path from two multiplicative rules}

Now let $p=7\bmod16$ be prime, $R$ the group of nonzero squares,
and $h=(p-1)/2$. The set $R$ contains one member of each opposite
pair since $-1$ is a nonsquare. We choose $b,c$ satisfying
\begin{equation*}
 b^2=2,\quad b,c+1\in R,\quad b+1,c\notin R\cup\{0\},\qquad
 z=\frac{(b+1)(c+1)}{bc}\text{ generates }R.                   \tag{3}
\end{equation*}
For each $r\in R$ take the two arcs
\begin{equation*}
            br\longrightarrow(b+1)r,\qquad
            cr\longrightarrow(c+1)r.                           \tag{4}
\end{equation*}
They give a permutation of the nonzero vertices alternating between
the two square classes. Its square on $R$ is multiplication by $z$,
so there is just one cycle. The two arcs for $r$ have the same
folded distance, with every pair represented.

Remove the first arc for $r=1,b$, that is, remove
$b\to b+1$ and $2\to b+2$. Join the two heads $b+1,b+2$, and
join $0$ to $b$. The heads start the two different paths of the cut
cycle. Joining the heads gives a path ending at the two old tails
and the other edge appends zero. The two lengths replaced are $[1]$
and $[b]$, exactly the new folded lengths. At most two pairs in any
affine image change their status. The remaining task is to make the
four slopes in (4) sufficiently independent in pairs.

\subsection*{Choosing the slopes}

In a splitting field take $\xi$ of order 16. Since
$\xi^p=-\xi^{-1}$, the element $d=\xi^2+\xi^{-2}$ is in $\mathbb F_p$
and $d^2=2$. Both $2+d$ and $2-d$ are nonsquares, since their square
roots $\xi+\xi^{-1}$ and $\xi^3+\xi^{-3}$ respectively are nonzero
and negated by Frobenius. Choose the square $b$ among $d,-d$.
Then $b+1$ is a nonsquare since $b(b+1)=2+b$. Put $g=(b+1)/b$.

For a generator $z$ of $R$, put $c=g/(z-g)$. Because $z/g$ is a
nonsquare, (3) holds exactly when $\chi(z-g)=1$, with $\chi$ the
quadratic character. The number of these choices is
\begin{equation*}
              \frac{\varphi(h)}2+O(2^{\omega(h)}\sqrt p),       \tag{5}
\end{equation*}
where $\omega$ counts distinct prime factors. Indeed the sum of
$\chi(z-g)$ on any subgroup of $\mathbb F_p^\times$ is bounded
in modulus by $\sqrt p$. Expand the subgroup indicator as the average
of the multiplicative characters trivial on that subgroup. After
scaling by $g$ each sum is a Jacobi sum up to a unit factor. It
has modulus one if the first character or the product is trivial
and $\sqrt p$ otherwise. Here characters are zero at zero. See
Conrad~\cite{conrad}.
Use inclusion and exclusion over the maximal proper subgroups of $R$
to obtain (5).

There are $\gg p/\log p$ choices. Indeed
$h/\varphi(h)\le 1+\omega(h)$ by bounding the $j$th prime factor
below by $j+1$, and $2^{\omega(h)}=O(h^{1/4})$ by absorbing primes
less than 16 into the constant. The map $z\mapsto c$ is injective.
Put $H=\lfloor\sqrt p/\log p\rfloor$. We may arrange that for
the entries $u,v$ at any two different positions of the list $b,b+1,c,c+1$,
\begin{equation*}
  ku+lv\ne0\pmod p\quad(1\le |k|,|l|\le H).                   \tag{6}
\end{equation*}
For the first two entries a relation forces
$2(k+l)^2-l^2=0\bmod p$. This integer is nonzero and for large $p$
has magnitude below $p$. For each of the other pairs each relation
removes at most one $c$, since even for $c,c+1$ the equation with
$k+l=0$ is impossible. The $O(H^2)$ exclusions fit (5).

For completeness there are infinitely many primes $7\bmod16$
by an elementary argument. For odd $x$, the integer $x^4+4x^2+2$
is $7\bmod16$. At any of its prime divisors $q$ choose a nonzero
root $w$ of $w-w^{-1}=x$ in a splitting field. Then
$(w^2+w^{-2})^2=2$, so $w^8=-1$ and $w$ has order 16.
Frobenius takes $w$ to $w$ or $-w^{-1}=w^7$, so $q$ is 1 or 7
modulo 16. At least one such divisor is 7 modulo 16. Taking $x$
a multiple of any finite list of these latter primes avoids them all.

\subsection*{Counting all bad pairs uniformly}

In (4) a multiplier just replaces the range of $r$ by either $R$
or $-R$. Call this coset $U$. Put
\begin{equation*}
          F(x)=\frac{(x\bmod p)-(p-1)/2}{p}.
\end{equation*}
For fixed $r\in U$ the two arcs have the same forward increment mod
$p$. They have different ordinary lengths after translation $t$
exactly when the two signed increments differ by $\pm p$. Hence
the number of good pairs in (4) is exactly
\begin{equation*}
 \sum_{r\in U}\left(
   F((b+1)r+t)-F(br+t)-F((c+1)r+t)+F(cr+t)
 \right)^2 .                                                   \tag{7}
\end{equation*}
This criterion also applies before the two edits even though the
edges are on a cycle.

Use normalized Fourier coefficients on $\mathbb F_p$, with frequencies
represented in $[-h,h]$. We have $\widehat F(0)=0$ and
$|\widehat F(j)|=1/(p|1-\exp(2\pi i j/p)|)\le 1/(4|j|)$ for $j\ne0$
by the geometric series and the chord bound. Thus the Fourier
$\ell^1$ norm is $O(\log p)$. Every product
$F(ur+t)F(vr+t)$ summed against $\chi(r)$ is $O(\sqrt p\,\log^2 p)$
uniformly, including $u=v$. Expand both functions and use the Gauss
sum bound at each frequency, with zero sum at frequency zero.
Consequently each sum over $U$ is half its complete sum up to this
error, since also the omitted zero contributes $O(1)$.

For $u=v$ the complete sum is $(p^2-1)/(12p)$. For different slopes
it has modulus bounded by
\begin{equation*}
 \frac p{16}
 \sum_{\substack{1\le |k|,|l|\le h\\ku+lv=0\bmod p}}
                  \frac1{|k|\,|l|}
       =O(p\log p/H).
\end{equation*}
Indeed at least one absolute frequency exceeds $H$ by (6), and
each frequency fixes the other. The four squares in (7) thus give
$p/6+O(\sqrt p\,\log^2 p)$ good pairs and the cross terms are within
the error. The two edits cost at most two pairs. Subtracting from
$h$ proves (2).

\section{Computational checks}

Run the integer checks with
\texttt{python verify\_affine\_cyclic\_defect.py}.
The tests cover 4,912 parallel pairs, 447,390 affine images of the binary
trees and 2,779,340 affine images of 118 paths. For larger orders
the check finds the complete range for (4) by sweeping all translations
on both square classes, then widens by two to enclose all defects
of the edited path. For example $p=20023,b=1209,c=17871$ gives
$6607\le D(a,t)\le6743$ for every multiplier and cut. This finite
example uses height 83 in the sense that the least maximum absolute
coefficient in a nontrivial two-slope relation with both coefficients
nonzero modulo $p$ is 83. The proof of (2) uses only (6).

A second script, \texttt{check\_orders.py}, compares the formula for
$J$ with explicit unit averages and checks the pair formula for 34,655
choices of order, distance and displacement through order 60. It also
compares the interval count with all translations through order 16.

\section*{Proof status and contributions}
Akram Younso directed the project. AI agents developed the mathematical
arguments, wrote the exposition and implemented the checks. No independent
human verification is claimed. The proofs above are mathematical arguments.
The accompanying Lean file checks the cleared quadratic identity on the ordered interval, the wrap calculation and the last strict mean inequality. It does not formalize the construction or the character estimates. The executable experiments test finite instances.
\paragraph{Reproducibility.}
The \href{https://github.com/Aky-lab/affine-cyclic-defect/releases/tag/v1.0}{version 1.0 archive} includes the code and replay instructions.
The manuscript and TeX source are licensed under
\href{https://creativecommons.org/licenses/by-sa/4.0/}{CC BY-SA 4.0}.

\section*{Research support}
We welcome support for continued mathematical research, especially
access to computational resources for proof search, independent
verification and formalization. Interested laboratories can contact
the project director at the address above.
\end{document}